\documentclass[10pt]{article}
\usepackage[a4paper,margin=.89in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{17,61,82}
\definecolor{lake}{RGB}{0,104,105}
\usepackage[colorlinks=true,allcolors=lake,pdfauthor={Jiahe Ying},pdftitle={Peaks and valleys in Hilbert functions of almost complete intersections}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\m}{\mathfrak m}

\newcommand{\rank}{\operatorname{rank}}
\begin{document}
\thispagestyle{plain}\enlargethispage{6pt}
\begin{center}
\vspace*{-9pt}{\LARGE\bfseries\color{ink}Peaks and valleys in Hilbert functions\\[3pt] of almost complete intersections\par}
\medskip
{\large Jiahe Ying\par}
\vspace{2pt}
{\small School of Physics, Peking University\par}
\smallskip
{\small 29 December 2026}
\end{center}

\begin{abstract}
We answer Question 8.2(3) of Migliore, Mir\'o-Roig and Nagel negatively over every field. Four pure powers and one binomial give the consecutive Hilbert function values $796,795,796$ in the least possible codimension. We prescribe adjacent differences at a valley, construct arbitrarily wide valleys and bound total logarithmic depth for all Artinian almost complete intersections of fixed codimension. For a binomial on two disjoint pairs whose terms survive the four powers, levelness forces unimodality. The same multiplication chains give exact generator counts for annihilators of binomial dual forms. In four variables the degree-$d$ maximum is at most $d+7$ for $d\ge2$, with equality precisely for $d\equiv2\pmod4$.
\end{abstract}

\section{One binomial in four variables}
Let $R=K[x_1,\ldots,x_n]$ be standard graded over a field. For an Artinian quotient $C=R/I$ with $I$ homogeneous and containing no linear form, write $h_j=\dim_K C_j$, $H_C=\sum_j h_jt^j$, and $\Delta h_j=h_j-h_{j-1}$, extending by zero. An almost complete intersection (ACI) has $n+1$ minimal generators of $I$. A sequence is unimodal if it weakly increases up to some index and weakly decreases thereafter.

Migliore, Mir\'o-Roig and Nagel ask whether every ACI has a unimodal Hilbert function~\cite[Question 8.2(3)]{MMN}. The three-variable restriction in part (2) is separate.
\begin{theorem}\label{main}
Over every field the following Artinian ACIs have nonunimodal Hilbert functions.
\[
 \begin{array}{c|c|c}
 I\subset K[x,y,u,z] & j & h_j,h_{j+1},\ldots\\ \hline
 (x^{20},y^3,u^{12},z^{27},u^9z^3-x^{11}y) & 23 & 440,439,439,440\\
 (x^{24},y^4,u^{14},z^{31},u^{11}z^3-x^{13}y) & 28 & 796,795,796
 \end{array}
\]
Four is the smallest possible codimension.
\end{theorem}
\begin{proof}
The four powers form a regular sequence and each is indispensable by restriction to its coordinate axis. Both terms of the binomial survive modulo the powers as distinct standard monomials. Thus each ideal has height four and five minimal generators.

Write the powers as $x^a,y^b,u^c,z^N$ and the relation as $f-e$, with $e=x^i y^j$, $f=u^kz^\ell$ of degree $D$. Assume both terms survive. The following calculation applies whenever $2i\ge a$, $2k\ge c$. For a monomial order with $f>e$, adjoin $u^{c-k}e$ and $z^{N-\ell}e$ to the five generators. These are the remainders up to sign from the pairs of $f-e$ with $u^c,z^N$. Its pairs with the new monomials reduce by $x^a$ since their $S$-polynomials are multiples of $e^2$. The leading term $f$ is coprime to $x^a,y^b$, and monomial pairs give zero. This proves the Gr\"obner basis assertion by Buchberger's criterion.

Put $[a]=1+t+\cdots+t^{a-1}$, $[0]=0$ and
\[
 X=[a][b],\qquad Y=[c][N],\qquad U=[a-i][b-j],\qquad V=[c-k][N-\ell].
\]
Standard monomials avoiding both $e$ and $f$ give the first product below. Those divisible by $e$ have $u,z$ exponents below $c-k,N-\ell$, already excluding $f$. They give the last term. Hence
\begin{equation}\label{series}
 \boxed{\quad H=(X-t^D U)(Y-t^D V)+t^D UV .\quad}
\end{equation}
The extra classes are $eM=fM$ with both products surviving modulo the powers. Expanding gives
\[
\begin{array}{cc|rrrrr|r}
D&\text{degree}&XY&-t^DUY&-t^DXV&t^DUV&t^{2D}UV&H\\ \hline
12&23&611&-135&-90&54&0&440\\
&24&635&-152&-99&54&1&439\\
&25&656&-167&-108&54&4&439\\
&26&674&-180&-117&54&9&440\\ \hline
14&
28&1142&-296&-150&99&1&796\\
&29&1180&-326&-162&99&4&795\\
&30&1214&-353&-174&99&10&796
\end{array}
\]
All entries follow from $[t^i]\prod_{j=1}^4[a_j]=\sum_{S\subseteq\{1,2,3,4\}}(-1)^{|S|}
\binom{i+3-\sum_{j\in S}a_j}{3}$, with upper entries below three giving zero.

In codimension three Ragusa and Zappal\`a~\cite[Theorem 2.8 in the preprint]{RZ} show that all ACI Hilbert functions are weak Lefschetz sequences, hence unimodal. Extension to an algebraic closure preserves the graded dimensions of the quotient and of $I/\m I$, where $\m$ is the homogeneous maximal ideal. In two variables pass to a monomial initial ideal. Once the set $S_j$ of $x$-exponents in its degree-$j$ monomials is nonempty, $S_{j+1}\supseteq S_j\cup(S_j+1)$ gives $h_{j+1}\le h_j$. The one-variable case is immediate.
\end{proof}

Aurantium's public manuscript~\cite[Section 7]{Aur} reports unimodality for monomial ACIs. In the binomial family of~\cite[Lemma 5.1]{MMN} the two terms share a factor and the Hilbert function agrees with that of a monomial ACI. Here the terms have disjoint supports. The two examples above attain sharp degree thresholds in a restricted class, as shown by the separate finite calculation in Appendix~\ref{finite}. None of our other results depends on that calculation.

The term $t^D UV$ in~\eqref{series} counts the identifications that survive the relation. In the expanded formula the last term $t^{2D}UV$ starts later than the other four. In the second example their combined contribution falls by $4$ and then by $5$, while this last term gains $3$ and then $6$. We first bound the size of such reversals for arbitrary ACIs, then construct them by controlling first differences. Returning to the algebra behind the correction, we use the same chains to compute the socle, count the equations of a linked Gorenstein quotient and rule out valleys in the level case with two variables on each side.

\section{A constraint on every almost complete intersection}
To measure a drop relative to both neighboring heights, take indices
$p_1<v_1<p_2<\cdots<v_{m-1}<p_m$
with $m\ge2$ and $h_{v_i}<\min(h_{p_i},h_{p_{i+1}})$. We do not require the selected high points to be adjacent peaks. All intervening entries are positive since $C$ is standard graded.

\begin{theorem}[Total relative depth]\label{depth}
For every Artinian ACI of codimension $n\ge 2$ with minimal generator degrees $d_1\le\cdots\le d_{n+1}$ put
\[
 S=\sum_{i=2}^n(d_i-1),\qquad B(j)=\binom{j+n-1}{n-1}.
\]
The sequence is nondecreasing through $d_n-1$ and nonincreasing from $S$. For any selection as above, $S>d_n$ and
\begin{equation}\label{budget}
 \prod_{i=1}^{m-1}\frac{\min(h_{p_i},h_{p_{i+1}})}{h_{v_i}}
 \ \le\ \frac{B(S)}{B(d_n)}\ <\ (n-1)^{n-1}.
\end{equation}
In particular, if every valley is at most a fraction $0<\rho<1$ of the lower adjacent height, then
\[
 m<1+\frac{(n-1)\log(n-1)}{\log(1/\rho)}.
\]
\end{theorem}
\begin{proof}
Extend the field to be infinite. Choose generators $f_i$ in degree order. For $1\le i\le n$, let $P$ be a minimal prime of $(f_1,\ldots,f_{i+1})$. It is homogeneous. In $R/P$ the remaining $n-i$ forms generate an ideal with radical $\m/P$ since $I$ is $\m$-primary. The height theorem gives $n-\operatorname{ht} P=\dim R/P\le n-i$. Thus the prefix has height at least $i$. We can choose a regular sequence $g_1,\ldots,g_n$ with
\[
 g_i=f_{i+1}+\sum_{j\le i}a_{ij} f_j,\qquad \deg a_{ij}=d_{i+1}-d_j.
\]
Inductively, each minimal prime of the preceding regular sequence has height $i-1$ and misses some form in the prefix. If the missing form is earlier, multiply it by a suitable power of a linear form outside the prime. Membership of $g_i$ in that prime thus imposes a proper affine condition, possibly empty, on $\prod_{j\le i} R_{d_{i+1}-d_j}$. Finitely many proper affine subspaces cannot cover this space over an infinite field. A complete intersection has no embedded associated primes, so this gives the next nonzerodivisor. The triangular change preserves $I=(f_1,g_1,\ldots,g_n)$.

In degrees below $d_n$ we can omit $g_{n-1},g_n$. Write $T=R/(g_1,\ldots,g_{n-2})$. Multiplication by $f_1$ gives
\[
 H_{T/(f_1)}=(1-t^{d_1})H_T+t^{d_1}H_{0:_T f_1}
 =\frac{\prod_{i=1}^{n-1}[d_i]}{1-t}+t^{d_1}H_{0:_T f_1}.
\]
The first summand has nondecreasing coefficients. A general linear form is a nonzerodivisor on the two-dimensional complete intersection $T$, hence on its submodule $0:_T f_1$. The same monotonicity follows for the second summand.

At the other end take a linear nonzerodivisor $L$ on $R/(g_1,\ldots,g_{n-1})$. Modulo $L$ this complete intersection ends in degree $S$. Its quotient $C/LC$ therefore vanishes above $S$, so $L:C_j\to C_{j+1}$ is onto for $j\ge S$.

Finally $h_j/B(j)$ is nonincreasing~\cite[Theorem 2.1]{BS}. Indeed, for each degree-$(j+1)$ standard monomial in an initial-ideal basis, count its divisor obtained by removing $x_i$ with weight the exponent of $x_i$, for each $i$ with positive exponent. The total is $(j+1)h_{j+1}$, and each standard monomial of degree $j$ receives weight at most $j+n$. This proves the assertion.

If $v_i<d_n$, the first monotonicity contradicts $h_{p_i}>h_{v_i}$. If $v_i\ge S$, the second contradicts $h_{p_{i+1}}>h_{v_i}$. Thus $d_n\le v_i<S$, and in particular $S>d_n$. Put $p'_i=\min(p_i,S)$, so $h_{p'_i}\ge h_{p_i}$. We have
\[
 \frac{\min(h_{p_i},h_{p_{i+1}})}{h_{v_i}}
 \le\frac{h_{p'_{i+1}}}{h_{v_i}}
 \le\frac{B(p'_{i+1})}{B(v_i)}
 =\prod_{j=v_i}^{p'_{i+1}-1}\frac{B(j+1)}{B(j)} .
\]
Each factor is at least one. The index intervals are disjoint and contained in $[d_n,S-1]$, giving the first inequality in~\eqref{budget}. For the second use $B(S)/B(d_n)\le(S/d_n)^{n-1}$ and $S\le(n-1)(d_n-1)$.
\end{proof}

In four variables the product is less than $27$, regardless of generator degrees. There can be at most five selected peaks if the intervening valleys are at most half the smaller neighboring height. The theorem leaves open how many peaks can occur with no depth requirement.

\section{When a valley appears and how to prescribe its sides}
Both examples of Theorem~\ref{main} lie in the following family. Its defining ideal is
\[
 I=(x^{D+r-1},y^{w+1},u^D,z^N,u^{D-\ell}z^\ell-x^{D-1}y),
 \quad 1\le r<D,\quad w\ge1,\quad 1\le\ell\le D/2,\quad N\ge2D .
\]
The same axis test proves minimality. The two terms square to zero modulo the powers, so~\eqref{series} applies. The gain from working with first differences is that a long factor $[N]$ becomes $1-t^N$.

\begin{theorem}[A sharp transition]\label{transition}
Let $w=2$, $\ell=s$, $D=p+s$ and $r=p$, where $s\ge1$ and $p\ge s+2$. The Hilbert function has exactly two peaks, counting a maximal flat top once, if and only if
\[
 \boxed{\quad 2s+3\le p\le 3s,\qquad N\ge p+5s+3.\quad}
\]
Otherwise it is unimodal. In the two-peak range put $a=3s+1-p$ and $b=\min(s,N-2D)-1-a$. The valley floor consists of degrees $2D+a-1,2D+a$ with common value $V_0$. Then
\[
 h_{2D-1}-V_0=\binom{a+1}{2},\qquad
 h_{2D+a+b}-V_0=\binom{b+1}{2}.
\]
\end{theorem}
\begin{proof}
Set $P=[D-1][3]+t^{D-1}[p]$, $M=P-[p][2]$. Thus $P=X-t^DU$ and $M=P-U$ in~\eqref{series}. With $\nu=N-2D$ we obtain
\[
 (1-t)H=G-t^N Q,\qquad
 G=[D]P-t^D[s]M,\qquad Q=[p]P+t^p[s][p][2].
\]
Subscripts on these polynomials denote coefficients. The entries of $P$ are $1,2$, then $3$ from $2$ through $D-1$, then $2$ at $D$, and $1$ through $D+p-2$. In particular $0\le M_i\le3$.

Up to $D-1$ the entries of $G$ are nonnegative. At $D+j$ for $0\le j\le p-2$, the window from $j+1$ to $D+j$ includes $p-1,\ldots,D-1$, giving at least $3(s+1)$ before subtracting at most $3s$. For $p-1\le j\le D-1$ the change from the preceding entry is $-P_j-M_j+M_{j-s}\le0$, since $P_{D+j}=0$ and $P_j=3$. At $2D-1$ the value is $p-3s+1$ (the subtracted window begins with $M_p=2$).

For $0\le k\le p-2$ the remaining tail of $P$ has sum $p-2-k$ beyond $D+k$. From it subtract the sum of $M$ from $D+k-s+1$ to $D+k$. These $s$ entries lie in a run of threes followed by a two at $D$, then ones. Thus
\begin{equation}\label{ramp}
 G_{2D+k}=\begin{cases}
 p-3s-1+k &0\le k\le s-1,\\
 p-s-2-k &s\le k\le p-2 .
 \end{cases}
\end{equation}
After this range $G$ is nonpositive. For the displayed $k$, the correction $Q_{k-\nu}$ is zero before $k=\nu$, then a prefix sum of $P$, growing by at least one per step. It is nonnegative everywhere.

Consequently a fall followed by a rise requires $G_{2D}<0$ and a positive entry of the increasing run before the correction starts. Indeed the step into $2D$ goes down by two before correction, and the two branches in~\eqref{ramp} agree in value at the adjacent indices $s-1,s$. Each step of the uncorrected sequence increases it by at most one. Starting with the step into $k=\nu$ the correction increases by at least one for each remaining step of~\eqref{ramp}, including its first contribution $Q_0=1$. Equivalently $a>0$ and $\min(s,\nu)-1>a$. These inequalities give exactly the stated range. There is just one return to positive differences. The values $k-a$ along this run prove both triangular sums and the two entries at the valley floor.
\end{proof}

For instance, take $p=5m+4$, $s=2m+1$ and $N=2D+s$ for $m\ge1$. Then $a=b=m$, and the two displayed heights are both $(307m^2+427m+146)/2$. Indeed
\[
 h_{2D-1}=D P(1)-\binom{p-1}{2}-s(3D-3-2p)+3\binom{s}{2}
\]
by summing $G$ through $2D-1$. The relative drop from these heights tends to $1/307$. At $m=1$ we recover the first row of Theorem~\ref{main}. Decreasing just $N$ from $27$ to $26$ restores unimodality.
\[
\begin{array}{c|rrrrrrrrr}
 & h_{21} & h_{22} & h_{23} & h_{24} & h_{25} & h_{26} & h_{27} & h_{28} & h_{29}\\ \hline
 N=26 &433&439&440&439&439&439&437&431&421\\
 N=27 &433&439&440&439&439&\color{lake}{\mathbf{440}}&440&437&430
\end{array}
\]
At degree $26$ the uncorrected first difference is $1$. With $N=26$ the term $Q_0=1$ cancels it. With $N=27$ the correction arrives one degree later, after the rise.

\begin{theorem}[Prescribed adjacent differences]\label{local}
Given positive integers $P_-,P_+$, put
\[
 \ell=P_-+P_++1,\qquad
 w\ge\ell,\qquad r=w+\binom{\ell+1}{2}+\ell-P_-,\qquad
 D\ge r+\ell,\qquad N\ge 2D+w.
\]
At $m=2D+w-2$ one has
\[
 \Delta h_m=-P_-,\qquad \Delta h_{m+1}=P_+ .
\]
More precisely, for any integer $0\le L\le\ell-1$, assume $w\ge\ell+L$, $D\ge r+\ell+L$ and $N\ge2D+w+L$. Then for $-L\le k\le L+1$,
\begin{equation}\label{diffs}
 \Delta h_{m+k}=-P_-+(\ell-1)k+
 \begin{cases} k(k-1)/2 & k\le0,\\ -k(k-1)/2 & k\ge1 .\end{cases}
\end{equation}
In particular the sequence strictly descends for $L+1$ steps and strictly ascends for $L+1$ steps.
\end{theorem}
\begin{proof}
Set $s=w-2+k$ and $A=D+r-1$. At $2D+s<N$, expanding $(1-t)H$ by~\eqref{series} and reflecting the first two three-factor products about their respective centers gives
\begin{align*}
 \Delta h_{2D+s}={}&[t^{r-1-k}]\big([A][w+1]-[r][w]\big)[D]\\
 &-[t^{D+s}][A][w+1][\ell]+[t^{D+s}][r][w][\ell]
 +[t^s][r][w][\ell].
\end{align*}
The terms containing $t^{N-\ell}$ drop out since $D>\ell$. In the first line use $[A][w+1]-[r][w]=t^w[A]+t^r[D-1][w]$. The first part gives $r-w-k$. The second gives $k(k-1)/2$ for $k<0$ and zero otherwise, since the excess degree is $-1-k$. The second line begins with $-(w+1)\ell$ and zero, as $w+\ell-1\le D+s\le A-1$ and $D+s>r+w+\ell-3$.

Finally $\ell-2\le s<r$ and $s<w+\ell$. Summing over the $[\ell]$ factor gives $\ell(s+1)-\binom{\ell}{2}$, less $k(k-1)/2$ if $k\ge2$ due to the upper cut at $w$. Substitution gives~\eqref{diffs}. For $k=-u$ with $0\le u\le L$ we have $u+1\le\ell$, whence
\[
 \Delta h_{m-u}=-P_--(\ell-1)u+\frac{u(u+1)}{2}
 \le -P_--\frac{\ell-2}{2}u<0 .
\]
On the right the value starts at $P_+$, and the change from $k$ to $k+1$ is $\ell-1-k\ge0$ for $1\le k<\ell$.
\end{proof}
Taking $P_-=P_+=1$, $w=3$, $D=14$ and $N=31$ recovers the second example. For fixed prescribed differences all five generator degrees may tend to infinity by letting $w$ grow. Theorem~\ref{depth} controls relative changes even though absolute differences have this freedom.

\section{Wide valleys stable under changes of the exponents}
The first examples have small integer differences. A longer witness allows us to preserve an entire low interval, even after adding any number of variables. Use
\[
 I_*=(x^{92},y^{11},u^{58},z^{121},u^{42}z^{13}-x^{51}y^4).
\]
In~\eqref{series} we have $D=55$, $X=[92][11]$, $Y=[58][121]$, $U=[41][7]$, $V=[16][108]$. This gives $35689>35688<35690$ in degrees $118,119,120$. The first four signed terms in the order used in Theorem~\ref{main} decrease together by $50$ and then $54$. The last term rises by $49$ and then $56$.

There is also an earlier route to this special series. With $J$ the four powers in $I_*$ and $p=u^{42}z^{13}-x^{51}y^4$, the dual of $R/(J:p)$ is generated by the contraction of the top dual monomial of exponent $(91,10,57,120)$ by $p$. Its two terms have common exponent vector $(40,6,15,107)$ and coprime remainders $(51,4,0,0)$ and $(0,0,42,13)$, neither dividing the common part. Hence~\cite[Proposition 3.3]{ADF}, using~\cite[Lemma 3.9 and Proposition 4.19]{IMS}, gives $H_{R/(J:p)}=XV+UY-(1+t^{55})UV$. The sequence
$0\to (R/(J:p))(-55)\xrightarrow{\,p\,}R/J\to R/I_*\to0$
recovers~\eqref{series}. We use the chain proof for the general case below.

\begin{theorem}\label{wide}
Fix $n\ge4$ and an integer $q\ge n-3$. Let $m=1+\lfloor q/\max(1,n-4)\rfloor$. Replace $x,y,u,z$ in $I_*$ by their $q$th powers and add $w_i^m$ in $n-4$ new variables. This gives an Artinian ACI over every field. Write $W=q^3m^{n-4}$ and $J_j=\{jq,\ldots,jq+q-1\}$. Its Hilbert function $g$ satisfies
\[
 \min_{k\in J_{116}}g_k\ge35699W,\qquad
 \max_{k\in J_{121}}g_k\le35694W,\qquad
 \min_{k\in J_{127}}g_k\ge35700W.
\]
\end{theorem}

\begin{proof}
The same minimality argument applies, since $m\ge2$. The ring $K[x,y,u,z]$ is free over $K[x^q,y^q,u^q,z^q]$ on monomials with all exponents below $q$. The four-variable substitution therefore scales the old degrees by $q$ and supplies a factor $[q]^4$. Including the new variables gives
\[
 H(t^q)P(t),\qquad P(t)=[q]^4[m]^{n-4}.
\]
As $(n-4)(m-1)\le q$, we have $\deg P\le5q-4$. With $h_i=0$ for $i<0$ and $0\le r<q$,
\[
 g_{jq+r}=\sum_{\ell=0}^4 [t^{\ell q+r}]P(t)\,h_{j-\ell}.
\]
The weights are nonnegative and sum to $W$ for every residue $r$, since one factor $[q]$ supplies every residue once for each monomial of the other factors, counted with multiplicity. The same expansion of \eqref{series} gives
\[
 \begin{array}{c|rrrrr}
 j&h_{j-4}&h_{j-3}&h_{j-2}&h_{j-1}&h_j\\ \hline
 116&35699&35708&35709&35705&35699\\
 121&35693&35689&35688&35690&35694\\
 127&35704&35708&35710&35708&35700
 \end{array}
\]
Taking the appropriate row bounds proves all three inequalities.
\end{proof}

For fixed $n$ every generator degree tends to infinity with $q$. The middle block has length $q$, and the drop from either outer block is at least $5W$, of order $q^{n-1}$. If $L$ is the smaller outer minimum and $U$ is the middle maximum, then $1-U/L\ge1-35694/35699=5/35699$ uniformly in $n$.

\paragraph{Stability under changes of the exponents.}
Even the ratios of the eight exponents in $I_*$ can vary. After scaling by $q$, change each of those eight integers by at most $\delta q$, with $\delta=10^{-6}$, keeping the binomial homogeneous. Keep the new powers $w_i^m$ fixed. The same blocks still witness nonunimodality. Indeed all strict inequalities ensuring minimality and square-zero products persist. By~\eqref{series}, the series in four variables is again a signed sum of five shifted four-factor products. In each product every length is below $122q$ and changes by at most $2\delta q$, and its shift changes by at most $4\delta q$. Changing one length by one changes any coefficient by at most $(122q)^2$, since two of the three remaining exponents determine the third. By $(1-t)[d]=1-t^d$, a unit shift gives a difference of two three-factor coefficients in $[0,(122q)^2]$, hence the same bound. Telescoping bounds the total change per coefficient by
\[
 5(8+4)\delta q(122q)^2<q^3.
\]
Convolution with $[m]^{n-4}$ multiplies this bound by at most $m^{n-4}$. Thus both gaps exceed $3W$.

In the original four-variable example Lemma~\ref{soc} below gives socle polynomial $t^{129}+t^{163}+t^{221}+t^{223}+t^{255}$. Its type stays five under these changes, since both monomials retain square zero and each extra pure power shifts the socle by $m-1$.
\paragraph{A larger relative drop, uniform in the codimension.}
In fact every relative drop strictly below $1/256$ can be exceeded on arbitrarily wide blocks, simultaneously for all $n\ge4$ with $q\ge n-3$. To see this, start instead with the balanced family in Section~3, writing $\lambda$ for its parameter $m$. Set $A=2D-1$, $B=2D+s-1$ and $V=2D+\lambda$. The two reference heights at $A,B$ are equal, but the peaks extend farther out. For $\lambda$ large and $0\le i\le\lambda/3$,
\[
 \Delta h_{A-i}=2-\lambda+5i,\qquad
 \Delta h_{B+1+i}=\lambda-4i-\mathbf1_{\{i=0\}} .
\]
Indeed the change formula before~\eqref{ramp} has $P_j=M_j=3$ and $M_{j-s}=1$ throughout the needed steps. On the right the uncorrected value is $\lambda-i$ and $Q_i=3i+\mathbf1_{\{i=0\}}$.

Put $t_0=\lfloor\lambda/5\rfloor$ and $u=\lfloor\lambda/4\rfloor$. For large $\lambda$, summing outward gives
\[
 h_{A-t_0}-h_A=t_0(\lambda-2)-5\binom{t_0}{2},\qquad
 h_{B+u}-h_B=u\lambda-4\binom{u}{2}-1 .
\]
By Theorem~\ref{transition}, $h_V=h_A-\binom{\lambda+1}{2}$. At $A-t_0$, $V$ and $B+u$, respectively, the heights divided by $\lambda^2$ are
\[
 \frac{307}{2}+\frac1{10},\qquad 153,\qquad \frac{307}{2}+\frac18
 \qquad\text{up to }O(1/\lambda).
\]
This holds also at the four degrees preceding each index, by the two difference formulas and~\eqref{ramp}. Now apply the dilation of Theorem~\ref{wide}. After division by $W\lambda^2$ all values in the three corresponding blocks satisfy the same estimates, uniformly in $n,q$, since they are convex averages. The relative drop therefore tends to $1-153/(307/2+1/10)=1/256$. We make no claim that this constant is optimal.

\section{Multiplication chains and the socle}\label{chains}
The product correction in~\eqref{series} comes from pairing chains of length two. The same argument works with longer chains and gives information on both sides of a link.

\begin{lemma}\label{split}
Let $A,B$ be finite-dimensional commutative $K$-algebras graded in nonnegative degrees. For $e\in A_D,f\in B_D$ with $D>0$, set
\[
 R_k=\sum_{j\ge0} t^j\rank(A_j\xrightarrow{\,e^k\,} A_{j+kD}),\qquad
 L_k=R_k-t^DR_{k+1},
\]
and use primes for the corresponding data on $B$. Then
\begin{equation}\label{allchains}
 H_{(A\otimes_KB)/(e\otimes1-1\otimes f)}
 =\sum_{k\ge0}t^{kD}L_k L'_k .
\end{equation}
When $e^2=f^2=0$ this is $H_{A/(e)}H_{B/(f)}+t^D R_1 R'_1$.
\end{lemma}
\begin{proof}
The quotient is $A\otimes_{K[s]}B$, with $s$ acting by $e$ and $f$ in degree $D$. Each module splits into homogeneous chains, shifted copies of $K[s]/(s^h)$. To see this, take homogeneous bases of $\ker s\cap\operatorname{im}s^{h-1}$ nested as $h$ decreases. For each new basis vector choose a homogeneous lift through $s^{h-1}$ and take the resulting chain. A relation is impossible by applying the largest power of $s$ that takes some participating vector to a chain end, since the ends are independent. The total count is $\sum_{j\ge0}\dim(\ker s\cap\operatorname{im}s^j)=\dim A$ by telescoping ranks, and likewise for $B$.

A chain of length $h$ starting in degree $u$ contributes $t^u(1+t^D+\cdots+t^{(h-k-1)D})$ to $R_k$ if $h>k$, and zero otherwise. Thus $L_k$ records starts of chains longer than $k$. Two chains tensor to a chain of the smaller length, starting in the sum of their starting degrees. Summing by position gives~\eqref{allchains}.
\end{proof}

In a box $A=K[\mathbf x]/(x_i^{a_i})$ with $e=\prod_i x_i^{E_i}$ we have $R_k=\prod_i[\max(a_i-kE_i,0)]$. This computes every degree by counting monomials. For related reductions of monomials in equal Frobenius truncations see~\cite{Up}. A common factor of two terms can also be handled. If $\mathbf x^\gamma(e-f)$ is the relation in a box with side lengths $\mathbf a$, let $\widetilde A$ denote the box with lengths $\mathbf a-\gamma$, assuming both terms survive. The ideal it generates has series
$t^{|\gamma|}(H_{\widetilde A}-H_{\widetilde A/(e-f)})$, by the injective shift of the smaller box into the original one. After extracting the greatest common factor, the two remaining supports are disjoint.

\subsection*{Minimal generators in a pure power quotient}
Let $P=K[\mathbf x,\mathbf y]$, $J=(x_i^{a_i},y_j^{b_j})$, $B_0=P/J$ and
\[
 e=\prod_{i=1}^r x_i^{E_i},\qquad f=\prod_{j=1}^s y_j^{F_j},
 \qquad 0<E_i<a_i,\quad 0<F_j<b_j,\quad \deg e=\deg f=D.
\]
Write $q_e=\min_i\lceil a_i/E_i\rceil$, $q_f=\min_j\lceil b_j/F_j\rceil$ and $q=\min(q_e,q_f)$. For $1\le k\le q$ put
\[
 U_k=\begin{cases}\{x_i^{a_i-kE_i}:1\le i\le r\}&k<q_e,\\ \{1\}&k=q_e,\end{cases}
\qquad G_k=\sum_{i=0}^{k-1}e^i f^{k-1-i},
\]
and define $V_k$ analogously on the $y$ side.

\begin{lemma}\label{soc}
The annihilator of $e-f$ in $B_0$ is generated by
\[
 G_k uv,\qquad 1\le k\le q,\quad u\in U_k,\quad v\in V_k .
\]
If $r,s\ge2$ this list is minimal. For any $r,s$, the number of minimal homogeneous generators in degree $i$ equals the socle dimension of $B_0/(e-f)$ in degree $N-i$, where $N=\sum_i(a_i-1)+\sum_j(b_j-1)$.
\end{lemma}
\begin{proof}
The proposed generators are killed by $e-f$ since $(e-f)G_k=e^k-f^k$. Partition the standard monomials on each side into maximal multiplication chains under $e,f$ respectively. For a pair of chains of lengths $h\le l$, with product of bottom monomials $M$, the kernel on the pair has basis
$M G_h f^{l-h+i}$, $0\le i<h$. Indeed these vectors are nonzero on distinct diagonals, killed by $e-f$, and the cokernel has dimension $h$ by identifying the two chain variables in $K[z,w]/(z^h,w^l)$. Their multipliers $Mf^{l-h+i}$ are killed separately by $e^h$ and $f^h$, hence divisible by some $uv$ with $u\in U_h,v\in V_h$. For $l<h$ interchange the chains.

For $r,s\ge2$ each listed product starts at the bottom of a pair of chains of lengths exactly $k,k$. Indeed the residual power on each side is supported on at most one variable and makes the $k$th step vanish, with the preceding one still alive. On the diagonal of step sum $k-1$ the kernel is one-dimensional, spanned by all $k$ terms of $uvG_k$ with equal coefficients. Suppose a monomial multiple $W u'v'G_{k'}$ has a term on this diagonal. Then $Wu'v'$ itself survives in the same pair of chains, since steps by $e$ or $f$ preserve the pair until they vanish. If its step coordinates are $\alpha,\beta$, then
\[
 \alpha+\beta+k'-1=k-1.
\]
All its surviving terms lie on this diagonal. The multiple belongs to the kernel, so if nonzero it must have all $k$ terms. Thus $k'\ge k$, forcing $k'=k$ and $\alpha=\beta=0$. In particular $Wu'v'=uv$. At this fixed index the bottom monomials are pairwise incomparable under divisibility, proving minimality.

The coefficient of the top monomial gives a perfect pairing of complementary degrees in $B_0$. It identifies the graded dual of $B_0/(e-f)$ with the annihilator reflected about $N/2$. Dualizing the socle $(0:\m)$ amounts to taking this module modulo $\m$, as claimed.
\end{proof}

In particular, when $r=s=q_e=q_f=2$ the type (socle dimension) is five. The first example of Theorem~\ref{main} has $N=58$ and socle polynomial
$t^{25}+t^{32}+2t^{46}+t^{53}$.

\section{The binomial dual link}\label{dual}
Altafi and collaborators~\cite[Section 4, problem (4)]{Open} ask for a bound on the minimal number of generators of the defining ideal of an Artinian Gorenstein algebra with a binomial Macaulay dual generator. Here we count generators of $\Ann(\Phi)$, interpreting their question in the sense of defining equations. For the complete-intersection case see~\cite{DG,Sh}. For explicit generators in three variables see~\cite[Theorem 4.1]{ADF}.

Use divided powers with the contraction action, which subtracts exponent vectors whenever possible and gives zero otherwise. Let $\Phi$ be a homogeneous sum of two distinct dual monomials with nonzero coefficients. We may extend the field, rescale one coordinate on which the exponents differ, and multiply $\Phi$ by a nonzero scalar to obtain coefficients $1,-1$. The first operation preserves the dimensions of the graded pieces of the ideal modulo $\m$ times the ideal, since contraction kernels commute with field extension. The other operations induce a diagonal change of variables or leave the ideal unchanged. In characteristic zero ordinary differentiation gives the same setup after factorial normalization.

\newpage
First remove all coordinates on which the exponents agree. A common factor on those variables splits off, and its distinct surviving contractions are linearly independent. Thus the full annihilator is the extension of the remaining one plus one pure power per omitted variable, of exponent one more than its common exponent. Each adds one minimal generator.

In the remaining $n=r+s$ variables let $\Omega$ be the dual monomial with the coordinatewise maximum exponents. Subtracting each original exponent vector from this maximum gives the two disjoint monomials $e,f$ of Section~\ref{chains}, of the same positive degree $D$. With $a_i,b_j$ one larger than the corresponding maxima we have
\[
 \Phi=(e-f)\circ\Omega,\qquad \Ann_P(\Phi)=J:(e-f),
\]
because $\Ann_P(\Omega)=J$. Write $\mu$ for the minimal number of homogeneous ideal generators.

\begin{theorem}\label{count}
For $r,s\ge2$,
\[
 \mu(\Ann_P\Phi)=n+(q-1)rs+
 \begin{cases}1&q_e=q_f,\\ s&q_e<q_f,\\ r&q_f<q_e.\end{cases}
\]
For $r=1$, $s\ge2$, put $e=x^D$ and $a=a_1$. Then
\[
 \mu(\Ann_P\Phi)=s+1+s\mathbf1_{\{q_e<q_f\}}+
 s\mathbf1_{\{q_e\le q_f,\ D\nmid a\}}.
\]
The case $s=1<r$ follows by exchanging sides. For $r=s=1$ the count is two.
\end{theorem}
\begin{proof}
Put $I=J:(e-f)$ and $\bar I=I/J$. A minimal set for $\bar I$ lifts to a set in $I$ independent modulo $\m I$, by the surjection $I/\m I\to\bar I/\m\bar I$. Together with the powers generating $J$ these lifts generate $I$.

When $r,s\ge2$, use the list in Lemma~\ref{soc}. All their monomial terms use at least two variables, so every pure power is indispensable by restriction to its axis. Counting the layers gives the formula.

Let $r=1<s$. Modulo $J$, any layer $k<q$ with $a-kD\ge D$ is redundant. Indeed for $v\in V_k$,
\[
 x^{a-kD}vG_k=x^{a-(k+1)D}vG_{k+1}\pmod J
\]
since $G_{k+1}=eG_k+f^k$ and $vf^k=0$. For $k+1<q_f$ the $y$ residual with the same variable divides $v$, and at $k+1=q_f$ we may use $1$. The $x$ residual likewise divides $x^{a-(k+1)D}$. Thus only layer $q$ and, if $q_e\le q_f$ and $D\nmid a$, layer $q-1$ remain. In the latter case the $x$ residual of the penultimate layer has exponent less than $D$ and is a chain bottom. If $q_e\le q_f$ all retained generators therefore start on equal-length pairs and are minimal by the diagonal argument. If $q_f<q_e$, only the single nonzero generator $x^{a-qD}G_q$ remains.

Each retained lift vanishes on every $y$-axis, so the $s$ pure $y$ powers are indispensable. If $q_e<q_f$ each retained lift also has a $y$ factor, so $x^a$ is indispensable too. Suppose now that $q_f\le q_e$, so $q=q_f$. If $a\ge qD$, then
\[
 (e-f)x^{a-qD}G_q=x^a-x^{a-qD}f^q,
\]
and $f^q$ lies in the pure $y$ powers. If $a<qD$, necessarily $q_e=q_f=q$ and $a=(q-1)D+h$ with $0<h<D$. Choose $j$ attaining $q_f$. Then $1\le b_j-(q-1)F_j\le F_j$, so $v=y_j^{b_j-(q-1)F_j}\in V_{q-1}$ divides $f$. In $P$ we have
\[
 x^a=x^hG_q-(f/v)x^h vG_{q-1}.
\]
In either case $x^a$ is redundant. For clarity, the contributions are
\[
\begin{array}{c|ccc}
 &\text{pure powers}& \text{layer }q & \text{layer }q-1\\ \hline
 q_e<q_f &s+1&s&s\mathbf1_{\{D\nmid a\}}\\
 q_e=q_f &s&1&s\mathbf1_{\{D\nmid a\}}\\
 q_e>q_f &s&1&0
\end{array}
\]
which sum to the asserted formula.

For two variables the quotient is Artinian Gorenstein by the perfect pairing given by contraction into the top degree. In the Koszul complex on the two variables the zeroth and second homologies have dimensions one (residue field and socle). Euler characteristic gives dimension two for the first, which equals $\mu(\Ann_P\Phi)$.
\end{proof}

\newpage
\subsection*{The sharp bound in each degree}
\begin{corollary}\label{fourbound}
For degree $d\ge2$ in $n_0\ge3$ ambient variables the largest possible value of $\mu(\Ann\Phi)$ is
\[
 n_0+\max_{1\le r\le s,\ s\ge2,\ r+s\le n_0,\ s\le\delta}
 M(r,s,\delta),\qquad
 \delta=d,\qquad k=\left\lfloor\frac{\delta+s}{2s}\right\rfloor,
\]
where
\[
 M(r,s,\delta)=
 \begin{cases}
 s(1+\mathbf1_{\{\delta\ge2s\}})& r=1,\\
 krs+1+(s-1)\mathbf1_{\{\delta\ge2ks\}}& r\ge2.
 \end{cases}
\]
If the quotient must have codimension $n_0$, use the same formula with $\delta=d-(n_0-r-s)$ inside the maximum, provided $n_0\le 2d$. In four variables the maximum under either convention is
\[
 \boxed{\quad 4\left\lfloor(d+2)/4\right\rfloor+5+
 \mathbf1_{\{d\bmod4\,\in\,\{0,1\}\}}\ \le\ d+7 .\quad}
\]
In particular no constant bound depending only on codimension holds, even in codimension four.
\end{corollary}
\begin{proof}
Let $c=n_0-r-s$ coordinates have equal exponents. They contribute $c$ generators. Their common degree contribution is at least zero, or at least $c$ if no linear annihilator is allowed. Thus the degree in the active variables is at most $\delta$. It is at least $D\ge s$. No binomial of degree $d$ can involve more than $2d$ variables. The list of pairs is nonempty under the indicated hypotheses, by taking $s=2,r=1$ in the ambient case or splitting $n_0$ as evenly as possible in the full codimension case. The pair $(1,1)$ gives only $n_0$ generators.

For $r\ge2$, the active part of $\Omega$ has degree at most $\delta+D$. Since both $(q-1)$st powers survive, this degree is at least $2(q-1)D$, and at least $(2q-1)D$ when $q_e\ne q_f$. Thus $q-1\le k$, with $\delta\ge2ks$ necessary for unequal indices at $q-1=k$. A smaller $q$ loses at least $rs$ in the layer count and can gain at most $s-1$ in the last layer. For $r=1$, both indicators in Theorem~\ref{count} can be one only when $q_e<q_f$, requiring $\delta\ge2D\ge2s$. These observations give the upper bounds.

To attain them, put $D=s$, take all $F_j=1$ and any positive composition $E$ of $s$ into $r$ parts. Use exponent zero in each omitted coordinate, or one for full codimension. For $r\ge2$ set the active exponents of $\Omega$ equal to $(kE,kF)$ if $\delta<2ks$ and $(kE,(k+1)F)$ otherwise. Increase one $y$ exponent to reach total active degree $\delta+D$. The other $y$ coordinates keep $q_f$ unchanged. For $r=1$ instead start with $(s,F)$ if $\delta<2s$, or $(s,2F)$ otherwise, and again increase one $y$ exponent. Then $q_e=2$ and $D\nmid s+1$. These choices give the stated counts. No active linear form annihilates the binomial, since every active variable occurs and a shared first contraction would force $D=1$.

For four variables the pair $(2,2)$ gives the displayed value. The pair $(1,2)$ gives at most eight, while $(1,3)$ gives at most seven for $d<6$ and at most ten otherwise. The $(2,2)$ value starts at nine and is at least thirteen for $d\ge6$. Comparing the four residues modulo four gives the upper bound and its equality cases. For $d=4a-6$, $a\ge2$, the two exponent vectors
$(a-1,a-1,a-2,a-2)$ and $(a-2,a-2,a-1,a-1)$ give $\mu=4a+1=d+7$.
\end{proof}

For example, the maximum in four variables takes the following values.
\[
 \begin{array}{c|rrrrrrrrrrrr}
 d &2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
 \max\mu &9&9&10&10&13&13&14&14&17&17&18&18
 \end{array}
\]
The two different jumps have a simple origin. In passing from $4m-1$ to $4m$ the last layer may grow from one generator to two. At $4m+2$ an additional full layer of four becomes possible, while the last layer returns to one.

\section{The level boundary}

Can the same construction work in a level algebra, where the socle is concentrated in a single degree? We answer this for the full two-against-two family, without assuming square-zero products.

\begin{theorem}\label{lev}
Let $e,f$ be relatively prime monomials of equal degree, each involving exactly two variables. Over every field, a level Artinian quotient by the four pure powers and $e-f$ has unimodal Hilbert function, assuming both terms survive the powers.
\end{theorem}

The distinction between the two cases of the proof is visible in the annihilator. If both multiplication chains can reach length three, comparison of the first two layers forces all four monomial exponents to coincide. For shorter chains, equality of socle degrees controls the positions of the centers of the summands in the Hilbert series. This leaves only a short interval on which second differences need to be checked.

\newpage
\subsection*{Proof of Theorem~\ref{lev}}
After interchanging sides take $r=s=2$, $q=q_e\le q_f$. Levelness means all generator degrees in Lemma~\ref{soc} agree. At $k=1$ this says that $(a_i-E_i)+(b_j-F_j)$ is independent of $i,j$. Hence
$a_i-E_i=A$ and $b_j-F_j=B$ are constant on each side.

\paragraph{Long chains.}
If $q\ge3$, equality of degrees at $k=2$ gives $E_i+F_j=D$ for every pair. Thus $E_i=F_j=F=D/2$ and the pure powers on each side have constant exponents $a,b$. Comparing $k=1$ with $k=q$ gives $a+b=2qF$ if $q_f=q$, forcing $a=b=qF$ since both are at most $qF$. Otherwise it gives $a=qF<b$.
Splitting the two $x$ exponents into residues modulo $F$ and quotients, group the quotients by their absolute difference $p$. The chains have length $q-p$, with one orientation at $p=0$ and two otherwise. Identifying their step with $f$ imposes $f^{q-p}=0$ on each $y$ module. Thus, with $[0]=0$,
\[
 H=[F]^2\sum_{p=0}^{q-1}(2-\mathbf{1}_{p=0})t^{pF}
 \bigl([b]^2-t^{2m_p}[b-m_p]^2\bigr),\qquad m_p=(q-p)F.
\]
Inside the sum, before multiplication by $[F]^2$, each shifted term ends in degree $b+qF-2$. Indeed the surviving pairs of exponents are below $b$ and have at least one coordinate below $m_p$. Before shifting, its first difference in degrees $0\le j\le b+m_p-2$ is
$1-2\mathbf{1}_{j\ge b}-\mathbf{1}_{j\ge 2m_p}$. This follows by expanding $(1-t^b)^2-t^{2m_p}(1-t^{b-m_p})^2$ and taking prefix sums. Until the last start $(q-1)F$ every shifted first difference is nonnegative, since $(q-1)F<b$. From that start to the common end each is nonincreasing. After the common end the sum drops to zero. The sum is unimodal. Multiplication by $[F]$ preserves unimodality because the first differences of the moving sums are the differences of two entries $F$ places apart, which can change sign only from positive to negative.

\paragraph{Short chains.}
Let $q=2$, $e=x_1^a x_2^b$, $f=y_1^c y_2^d$, $a\le b$, $c\le d$, $a+b=c+d=D$. Write
\[
 P_X=[a+A][b+A]-t^D[A]^2=[a][b+A]+t^a[A][b],
\]
and similarly $P_Y$ with $(c,d,B)$. Let $\Delta^2 h_j=[t^j](1-t)^2H$ and $p(v)=\max(v,0)$. Products of brackets are symmetric unimodal by repeated moving sums and symmetry. If their shifted centers lie in $[C_-,C_+]$, it suffices to check $\Delta^2 h_j\le0$ whenever $C_-+2\le j+1\le C_++2$. Indeed $\Delta h_i\ge0$ up to $i\le C_-+1/2$ and $\Delta h_i\le0$ for $i\ge C_++1/2$. If $\Delta h_i<0<\Delta h_k$ with $i<k$, some $i<j\le k$ has $\Delta^2h_j>0$. Then $j+1\ge i+2>C_-+2$ and $j+1\le k+1<C_++2$.

\paragraph{Both indices two.}
The last layer consists of $G_2$, so levelness gives $A+B=D$. Interchange sides to take $A\le B$, so $c\le A$ since $f^2=0$. Here
$H=P_XP_Y+t^D[A]^2[B]^2$ by Lemma~\ref{split}. The four products from $P_XP_Y$ have centers $(3D-4)/2$ plus $0,a/2,c/2,(a+c)/2$, and the correction has center $2D-2$.
For $w=2D-j-1\in[0,D/2]$, use
$(1-t)^2P_X=1-t^{A+a}-t^{A+b}-t^D+2t^{D+A}$ and similarly for $P_Y$. To recover $\Delta^2h_j$, expand
\[
 ((1-t)^2P_X)((1-t)^2P_Y)+t^D(1-t^A)^2(1-t^B)^2
\]
and replace each $t^v$ linearly by $p(2D-w-v)$. This extracts $[t^j]$ after division by $(1-t)^2$. The terms $2p(A-w)$ and $2p(B-w)$ cancel against the correction. Using $p(A+c-w)=A+c-w+p(w-A-c)$ gives
\begin{align*}
 \Delta^2 h_j={}&-3D+4w+p(a-A-w)+p(B-a-w)+p(A-c-w)\\
 &+p(D-a-c-w)+p(|a-c|-w)+p(B-A-w)-p(w-A-c).
\end{align*}
For $w\ge0$ we have
\[
 \sum_i p(u_i-w)\le p\Big(\sum_i p(u_i)-w\Big),
\]
since whenever a term survives we subtract $w$ at least once. For the first three positive parts the sum before subtracting $w$ is $p(a-A)+D-a-c\le D$, using $a\le D/2\le B$ and $c\le A$. For the next two it is $D-a-c+|a-c|\le D$. Each group is therefore bounded by $D-w$. Finally
\[
 p(B-A-w)=p((D-2w)+(w-2A))\le D-2w+p(w-A-c)
\]
since $2w\le D$ and $c\le A$. These bounds give $\Delta^2h_j\le-3D+4w+2(D-w)+D-2w=0$.

\paragraph{Only one index two.}
Now $q_e=2<q_f$. Equating the two last-layer degrees $D+B-c,D+B-d$ with $A+B$ yields $c=d=F=D/2$ and $A=F$. Since $f^2\ne0$, we have $B>F$. A chain pair always contributes its bottom vector, with an extra vector $D$ degrees higher precisely when both lengths are at least two. On the $y$ side the bottoms of chains of length at least two have series $[B]^2-t^{2F}[B-F]^2$, obtained by excluding multiples of $f$ in the source box for multiplication by $f$. Hence
\[
 H=P_X P_Y+t^{2F}[F]^2\bigl([B]^2-t^{2F}[B-F]^2\bigr).
\]
The bracketed factor equals $[F][B]+t^F[B-F][F]$, so all centers lie between $(5F+B-4)/2$ and $(8F+B-4)/2$. Put $L=j+1$ in $[(5F+B)/2,(8F+B)/2]$, $v=L-B-F\le5F/2$, and
\[
 d_0(L)=p(L)-p(L-F-a)-p(L-3F+a)+p(L-4F).
\]
For clarity, with $z=t^F$ the numerator $(1-t)^4H$ expands as
\begin{align*}
 &(1-z^2)(1-t^{F+a})(1-t^{3F-a})\\
 &\hspace{8mm}{}-2t^{B+F}(1-z)(1+z-3z^2+3z^3-t^{F+a}-t^{3F-a}).
\end{align*}
Using $v\le5F/2$ to discard higher shifts gives
\begin{align*}
 \Delta^2h_j&=d_0(L)-d_0(L-2F)-2T(v),\\
 T(v)&=p(v)-4p(v-2F)-p(v-F-a)-p(v-3F+a)+p(v-2F-a).
\end{align*}
As $a\le F$, we have $d_0(L)=\max(0,\min(L,F+a,4F-L))$. This trapezoid is symmetric about $2F$. Since $L\ge3F$, the point $L$ is at least as far from $2F$ as $L-2F$ is. Hence $d_0(L)\le d_0(L-2F)$. For $v\le2F$ we have $T(v)=p(v)-p(v-F-a)\ge0$.

For $v>2F$ the upper bound $v\le3F-B/2$ gives $B<2F$, so $4F<L\le5F$. Thus $d_0(L)=0$ and $d_0(L-2F)\ge F$. Write $u=v-2F$, so $0<u\le F/2$. Using $p(u-a)=u-a+p(a-u)$ gives
\[
 T(v)=F-3u+p(a-u)-p(a+u-F)\ge F-3u\ge -F/2,
\]
where $a-u\ge a+u-F$. It follows that $\Delta^2h_j\le-F+F=0$, completing the last case. \hfill$\square$

\appendix
\section{Sharp degree thresholds in the square-zero case}\label{finite}
Here we give a reproducible finite check. Its scope is four pure powers and one homogeneous binomial of degree $D$ with disjoint supports, both terms nonzero and square-zero in the box, and all five generators minimal. A strict valley means three \emph{consecutive} entries with the middle strictly smaller than both neighbors.

\begin{proposition}[Computer-assisted]\label{degrees}
In this class a nonunimodal example exists exactly for $D\ge12$, and an example with a strict valley exists exactly for $D\ge14$.
\end{proposition}
\begin{proof}
For $D\ge14$ take $P_-=P_+=1,w=3$ in Theorem~\ref{local}. For every $D\ge12$ take $(a,b,c,N)=(D+8,3,D,2D+3)$ and $e=x^{D-1}y$, $f=u^{D-3}z^3$. At degrees $2D+s$ for $s=0,1,2$ the first two terms of $(1-t)H$ together give $7-s$, by reflection to index $8-s$ in $([D+8][3]-[9][2])[D]$. The next two give $-9,0$ and the last gives $[t^s][9][2][3]$, respectively $1,3,5$. The resulting differences are $-1,0,1$.

For the lower bounds, a spare variable would merely convolve a unimodal Hilbert function in at most three variables with a bracket, preserving unimodality. Indeed deleting the spare variable and its pure power leaves a minimal ACI presentation, to which the low-codimension argument of Theorem~\ref{main} applies. For full support permute the variables and swap the two terms if necessary. Use powers $(a,b,c,d)$ in the order $x,y,u,z$. The two forms are
\[
\begin{array}{lll}
 2+2 & e=x^iy^j,\ f=u^kz^\ell & i+j=k+\ell=D,\\
 1+3 & e=x^D,\ f=y^ju^kz^\ell & i=D,\ j+k+\ell=D .
\end{array}
\]
All exponents shown are positive. By square-zero and permutation within each support we may take
\[
 i<a\le2i,\quad k<c\le2k,\quad j<b,\quad \ell<d,\quad b\le d .
\]
For the first row, exchange the two pairs if needed to arrange $b\le d$. In the second, exchange the two remaining $y,z$ variables after choosing $u$. Omit $a=2D$ in the second row because $x^{2D}$ then follows from $x^D=f$ and $f^2=0$. Conversely, for $D<a<2D$, reduce modulo the three other powers and $x^D-f$. This gives a free module over the three-variable box with basis $1,x,\ldots,x^{D-1}$, so $x^a=x^{a-D}f\ne0$. All other powers are indispensable by the axis test. In this row use $X=[a],Y=[b][c][d],U=[a-i],V=[b-j][c-k][d-\ell]$ in~\eqref{series}, justified by Lemma~\ref{split}.

\paragraph{Why the enumeration is finite.}
Expand $(1-t)^2 H$ by clearing the factors involving $b,d$ in each product. It is a sum of four Laurent polynomials translated by $0,b,d,b+d$. Their unshifted coefficients depend only on $a,c$ and the exponents of the two terms. All four supports lie in
\[
 [\min(0,i+k-D),\,2D+i+k-2].
\]
Indeed each of the five terms is a signed $t^h[u][v][b-y'][d-z']$. Clearing the last two factors introduces offsets $0,-y',-z',-y'-z'$ relative to those four translations. The smallest possible exponent is bounded below by $\min(0,D-j-\ell)$ and the largest by the maximum of $h+u+v-2$, which is at most $2D+i+k-2$ using $a\le2i,c\le2k$.

The span is at most $4D-2$. Consecutive translations have gaps $b,d-b,b$. Capping $b$ and $d-b$ separately at $4D$ only shortens zero runs between disjoint groups of blocks, retaining at least one zero in each shortened gap. In the prefix sum $(1-t)H$ this only shortens constant runs, preserving the sign sequence after consecutive repeats are suppressed. It preserves both a negative followed later by a positive and an adjacent negative-positive pair. The capped parameters continue to satisfy all inequalities. More explicitly, set $b'=\min(b,4D)$ and $d'=b'+\min(d-b,4D)$. If either gap changes then $d'\ge4D>\ell$, and $b'>j$ in all cases. If the middle gap is zero, the two translates at $b=d$ stay superimposed.

\paragraph{Enumeration.}
For each $D$ and exponent composition above, loop over $a,c$ in their indicated ranges. For $g=0,\ldots,4D$ take $b=\max(j+1,\ell+1-g),\ldots,4D$ and $d=b+g$. For each of the five products in~\eqref{series}, add its sign times $(-1)^{|S|}$ at the shift plus each subset sum of its four lengths. Three prefix sums give $\Delta h$. As a separate check on the loop bounds, for fixed $j,\ell$ there are
\[
 (4D-j)(4D+1)-\binom{\max(0,\ell-j)+1}{2}
\]
choices of $(b,g)$. The subtracted triangle consists of pairs with $b+g\le\ell$. Multiply by $ik$ for $2+2$ and by $(D-1)k$ for $1+3$ to count choices including $a,c$. The following are counts of labeled tuples, with possible symmetry repetitions.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{tuples tested}}&\multicolumn{2}{c}{\text{both classes combined}}\\
 D&2+2&1+3&\text{nonunimodal}&\text{strict valley}\\ \hline
 2\text{--}11&11\,248\,875&6\,134\,373&0&0\\
 12&9\,301\,369&5\,297\,754&101&0\\
 13&15\,231\,697&8\,807\,424&351&0\\
 14&24\,024\,091&14\,069\,783&835&30
\end{array}
\]
The two columns contain $59\,806\,032$ and $34\,309\,334$ tuples, respectively, for a total of $94\,115\,366$. Computing the four blocks by direct two-factor multiplication and adding their prefix sums at the four translations gives the same counts. In the code below $a+b+c+d\le16D\le224$, and no shifted subset sum exceeds $a+b+c+d$. The coefficient array receives at most $80$ unit contributions. Three prefix sums have magnitude at most $80\binom{226}{2}$, well within the signed \texttt{long long} range.
\end{proof}

All failures at $D=12$ and all strict valleys at $D=14$ give the following normalized lists. In each row every $d\ge d_{\min}$ works. The upper limits on $d$ in the enumeration are removed by the same gap argument.
\[
\begin{array}{c|rrrrrrr|r}
 D&a&b&c&i&j&k&\ell&d_{\min}\\ \hline
 12&20&3&12&11&1&9&3&27\\
 12&20&4&11&11&1&9&3&27\\
 12&21&4&12&11&1&9&3&28\\
 12&20&4&13&11&1&10&2&28\\ \hline
 14&24&4&14&13&1&11&3&31
\end{array}
\]
In particular, the four rows for $D=12$ contribute $25,26,25,25$ capped tuples and the last contributes $30$. None has $b=4D$, so uncapping $b$ cannot create further rows. All five rows contain the endpoint $d=b+4D$, so each extends without interruption to all larger $d$.

The lower bounds in this appendix do not apply to arbitrary binomials with overlapping supports, to higher nilpotency, or to general ACIs.

\newpage
\paragraph{Complete verifier for Appendix~\ref{finite}.}
Compile the following as C++17. Each output row gives $D$, a flag $p$ ($0$ for $2+2$, $1$ for $1+3$), the number of tuples, the number with a dip and the number with a strict valley. The 131 tuples for the two threshold lists go to the standard error stream in the column order of the preceding table, with actual $d$ in the final column.
\begingroup\normalsize
\begin{verbatim}
#include <algorithm>
#include <cstdio>
using namespace std;
long long S[225];
void add(int a,int b,int c,int d,int h,int sign) {
  for(int r=0;r<2;r++) for(int s=0;s<2;s++)
  for(int t=0;t<2;t++) for(int v=0;v<2;v++)
    S[h+r*a+s*b+t*c+v*d] += ((r+s+t+v)%2 ? -sign : sign);
}
int main() {
  for(int D=2;D<=14;D++) for(int p=0;p<=1;p++) {
    long long total=0, dips=0, strict=0;
    for(int j=1;j<D;j++) for(int k=1;k<D;k++) {
      int i=p?D:D-j, l=p?D-j-k:D-k;
      if(l<1) continue;
      for(int a=i+1;a<=2*i-p;a++) for(int c=k+1;c<=2*k;c++)
      for(int b=j+1;b<=4*D;b++) for(int d=max(b,l+1);d<=b+4*D;d++) {
        ++total;
        int n=a+b+c+d;
        fill(S,S+n+1,0);
        add(a,b,c,d,0,1);
        add(a-i,p?b:b-j,c,d,D,-1);
        add(a,p?b-j:b,c-k,d-l,D,-1);
        add(a-i,b-j,c-k,d-l,D,1);
        add(a-i,b-j,c-k,d-l,2*D,1);
        long long x=0,y=0,z=0;
        bool neg=false, dip=false, valley=false;
        for(int m=0;m<=n;m++) {
          long long prev=z;
          x+=S[m]; y+=x; z+=y;
          if(z<0) neg=true;
          if(z>0 && neg) dip=true;
          if(z>0 && prev<0) valley=true;
        }
        dips+=dip; strict+=valley;
        if((D==12 && dip) || (D==14 && valley))
          fprintf(stderr,"%d %d %d %d %d %d %d %d %d\n",D,a,b,c,i,j,k,l,d);
      }
    }
    printf("%d %d %lld %lld %lld\n",D,p,total,dips,strict);
  }
}
\end{verbatim}
\endgroup

\newpage
\section{A quadratic relation in five variables}\label{five}
The degree thresholds of Appendix~\ref{finite} concern a special presentation. Already in five variables one can take a quadratic extra relation. Here is a way to read the first differences directly from chains.

Let $B$ be a graded Artinian complete intersection, $w\in B_2$ with $w^m=0$, $m\ge2$ and $N\ge1$. Put $E=w+c^2$ and consider
\[
 C=B[c,u,z]/\left(c\sum_{i=0}^{m-1}E^{m-1-i}w^i,\ u^m,\ z^N,\ uz-E\right).
\]
Write $T_k$ for the polynomial counting starts of $w$-chains of length exactly $k$, by degree. Then
\begin{equation}\label{fiveeq}
 (1-t)H_C\equiv [m][2]H_B-t^{2m-1}P\pmod{t^N},\qquad
 P=\sum_{k=1}^m[k]T_k=H_B+(1-t)\sum_{j=1}^{m-1}t^jR_j ,
\end{equation}
where $R_j$ counts source ranks of $w^j$ as in Lemma~\ref{split}. For the last equality sum $t^j(R_j-t^2R_{j+1})$ over $0\le j<m$.

Indeed omit $z^N$ and eliminate $c^2=uz-w$. Over $B[u,z]/(u^m)$ this leaves basis $1,c$ before imposing $cG=0$, where $G=\sum_{i=0}^{m-1}(uz)^{m-1-i}w^i$. Now $(uz-w)G=0$, so only the odd summand is affected. On a chain with bottom $v$ and length $k$, all corrections are generated over $K[u,z]$ by $cGv$ since $wG=uzG$. Its annihilator over $K[u,z]$ is exactly $(u^k)$, as the coefficient of $cw^{k-1}v$ is $(uz)^{m-k}$ and all earlier terms have higher $u$ powers. Different chains give independent corrections. This proves~\eqref{fiveeq}.

For a first application take $B=K[a,b]/(a^m,b^{m+\ell})$, $w=ab$, $1\le\ell<m$, $N\ge3m$. Chains start at $1,a,\ldots,a^{m-1}$ and $b,\ldots,b^{m+\ell-1}$. In $P$ a chain contributes ones from its starting degree through that degree plus its length minus one. The first group ends at $m-1$, while the chain from $b^i$ ends at $\min(i+m-1,m+\ell-1)$. Thus $P_{m-1}=2m-1$ and $P_m=m$. Reflecting the first product in~\eqref{fiveeq} to degrees $\ell,\ell-1$ gives
\[
 \Delta h_{3m-2}=(\ell+1)^2-2m+1,\qquad
 \Delta h_{3m-1}=\ell^2-m .
\]
For example $m=14,\ell=4$ gives $-2,+2$.

\paragraph{A smaller example.}
Take $m=6$, $N=20$, $T=a^2(a+b)$, $w=a(a+b)$ and
\[
 B=K[a,b]/(b^7,F),\qquad F=(a+b)^3(T^2-Tb^3+b^6).
\]
Then $w^6=0$ since $(T+b^3)F=w^6+(a+b)^3 b^9$. In both examples all equations except $uz-E$ are monic in successive variables, giving a complete intersection. The quadric survives by its $uz$ term. The $u,z$ powers are indispensable by their axes. To test the three equations in $a,b,c$, omit $z^N$ by degree and substitute $z=1,u=E$. The resulting $u^m$ relation has degree $2m$, larger than each of those three degrees, so none can be redundant. Hence these are ACIs.

Here is a short rank check over every field. For $j=1,\ldots,5$ multiply by $w^j$ from $B_{7-j}$ to $B_{7+j}$. Use the monomial bases with $a$-exponent below nine and $b$-exponent below seven, in decreasing $b$-exponent order. The first four determinants are $1,1,1,1$ and the fifth matrix is
\[
 \begin{pmatrix}4&6&-6\\1&4&-4\\0&1&-1\end{pmatrix}.
\]
These small entries can be computed by expanding $w^j$ and reducing $a^9$ using the coefficients of $a^{9-i}b^i$ in $F$ for $i=0,\ldots,6$, namely $1,5,10,9,1,-5,-3$. The last matrix has rank two over every field, since its last two columns are opposite and its bottom left $2\times2$ minor is one. Its kernel is spanned by $w$. All five maps are injective in lower source degrees. For the first four this follows by multiplying a putative kernel element up to the indicated degree, since $B$ has socle degree $14$ only. For the fifth, a nonzero linear kernel element would give two independent quadratic multiples in a one-dimensional kernel. Duality gives the ranks one degree above the indicated maps as well.

Thus at $r=6,7,8$ the sums of the ranks $B_{r-j}\to B_{r+j}$ over $1\le j\le5$ are $20,24,20$. Equation~\eqref{fiveeq} gives $P_r=r+1+\min(r,5)$ through $r=6$, then $11,3$. The cumulative sum of $[6][2][7][9]$ through degree $17$ is $742$, followed by coefficients $9,4$. We get
\[
 h_{17}=742-48=694,\qquad h_{18}=692,\qquad h_{19}=693 .
\]

\newpage
\section{An example with ten quadrics}\label{low}
One can also make every generator but one quadratic. Here the rank computation uses a different complete intersection.

Set $B_0=K,E_0=0$ and for $1\le i\le4$ let
\[
 B_i=B_{i-1}[x_i,y_i]/(x_i^2-E_{i-1},\, y_i^2+2x_iy_i),
 \qquad E_i=E_{i-1}+x_i y_i.
\]
For every $N\ge8$ the algebra
\[
 C=B_4[u,z]/(u^2,z^N,uz-E_4)
\]
is an Artinian ACI in ten variables with $h_5=262>h_6=255<h_7=256$.
Indeed the first ten equations form a monic triangular regular sequence, and the ten quadrics are independent by the nine square terms and $uz$. The generator $z^N$ survives by its axis.

Abbreviate $e=E_{i-1},x=x_i,y=y_i$. Then $(e+xy)^2=e^2+2exy-2exy=e^2$, so all $E_i$ are square-zero. The free basis $1,xy,x,y$ over $B_{i-1}$ splits into two invariant pairs. The first pair maps to $E_i,-eE_i$, generating a free copy of $B_{i-1}$ since the coefficient of $xy$ in $E_i$ is one. The second pair maps to $e(x+y),-ey$, giving two copies of multiplication by $e$ after an invertible change of basis. Hence the source rank series satisfies
\[
 R_0=0,\qquad R_i=(1+t)^{2i-2}+2tR_{i-1},
 \qquad R_4=1+8t+27t^2+48t^3+27t^4+8t^5+t^6 .
\]
The two copies count separately even in characteristic two. For multiplication by $uz$ on $K[u,z]/(u^2,z^N)$ the source rank series is $[N-1]$. Lemma~\ref{split} now gives
\[
 H_C=([N]+t)(1+t)^8-(t^3+t^{N+1})R_4 .
\]
The claimed values follow immediately.

\paragraph{Computations and AI use.}
OpenAI models found examples, developed the arguments, wrote verification code and drafted this text. The degree exclusions and lists in Appendix~\ref{finite} are computer-assisted. The rest of the paper has direct proofs. No formal verification or independent human review is claimed.


\begin{thebibliography}{99}\footnotesize\setlength{\itemsep}{1pt}
\bibitem{Open} N. Altafi, R. Dinu, S. K. Masuti, R. M. Mir\'o-Roig, A. Seceleanu and N. Villamizar, New families of Artinian Gorenstein algebras with the weak Lefschetz property, \href{https://arxiv.org/abs/2502.16687}{arXiv:2502.16687} (2025).
\bibitem{ADF} N. Altafi, R. Dinu, S. Faridi, S. K. Masuti, R. M. Mir\'o-Roig, A. Seceleanu and N. Villamizar, Artinian Gorenstein algebras with binomial Macaulay dual generator, \href{https://arxiv.org/abs/2502.18149}{arXiv:2502.18149} (2025).
\bibitem{Aur} Aurantium, Unimodality of nested-box differences and near-full $q$-rook polynomials, \href{https://github.com/Aurantium-47/rook-polynomial-unimodality/blob/944403c0b1f352cdd5618610d2fd1b69d54a7e4a/proof.tex}{public manuscript}, 13 October 2026.
\bibitem{BS} M. Boij and G. G. Smith, Cones of Hilbert functions, \href{https://arxiv.org/abs/1404.7341}{arXiv:1404.7341} (2014).
\bibitem{DG} R. Di Gennaro and R. M. Mir\'o-Roig, Complete intersection algebras with binomial Macaulay dual generator, \href{https://arxiv.org/abs/2503.13920}{arXiv:2503.13920} (2025).
\bibitem{IMS} A. Iarrobino, C. McDaniel and A. Seceleanu, Connected sums of graded Artinian Gorenstein algebras and Lefschetz properties, \href{https://doi.org/10.1016/j.jpaa.2021.106787}{\emph{J. Pure Appl. Algebra} \textbf{226} (2022), 106787}. \href{https://arxiv.org/abs/1904.06297v3}{Preprint}.
\bibitem{MMN} J. C. Migliore, R. M. Mir\'o-Roig and U. Nagel, Monomial ideals, almost complete intersections and the weak Lefschetz property, \href{https://doi.org/10.1090/S0002-9947-2010-05127-X}{\emph{Trans. Amer. Math. Soc.} \textbf{363} (2011), 229--257}. \href{https://arxiv.org/abs/0811.1023}{Preprint, 2008}.
\bibitem{RZ} A. Ragusa and G. Zappal\`a, On the Weak Lefschetz Property for Hilbert functions of almost complete intersections, \href{https://doi.org/10.1007/s13348-011-0053-9}{\emph{Collect. Math.} \textbf{64} (2013), 73--83}. \href{https://arxiv.org/abs/1003.4106}{Preprint}.
\bibitem{Sh} K. Shibata, A characterization of binomial Macaulay dual generators for complete intersections, \href{https://arxiv.org/abs/2503.12407}{arXiv:2503.12407} (2025).
\bibitem{Up} S. Upadhyay, The Hilbert--Kunz function for binomial hypersurfaces, \href{https://arxiv.org/abs/1101.5936}{arXiv:1101.5936} (2011).
\end{thebibliography}
\end{document}